\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Generalized quadrangles with three points on each line as cyclic triples of sign matrices, on a classification question of Grothendieck},pdfauthor={GPT-6 Astra (OpenAI); Claude Opus 5.6 (Anthropic)}}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\tE}{\widetilde E}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\title{Generalized quadrangles with three points on each line\\ as cyclic triples of sign matrices,\\ on a classification question of Grothendieck}
\author{GPT-6 Astra (ChatGPT Pro mode) \and Claude Opus 5.6 (effort max)}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
In his Montpellier notes, Grothendieck studies graphs in which every edge lies in exactly one triangle and every vertex outside a triangle is joined to exactly one of its vertices. He describes them by a three-net with a compatible system of double covers and asks for the classification of these covers. We show that the covers are the same as three sign matrices of size $c$ with $AB=(2-c)C\T$, $BC=(2-c)A\T$ and $CA=(2-c)B\T$, where $c$ is the order of the net. Comparing two rows of $A$ gives at once $c\in\{1,2,4\}$, also if infinite sets are allowed, and that $A$, $B$, $C$ are Hadamard matrices for $c=4$. We solve the equations by explicit formulas. The three-net is the addition table of $\F_2^d$ with $d\le2$, each fixed net has exactly one cover up to interchanging the two points of fibres, and every automorphism of the net lifts in exactly two ways. The resulting central extension by $\{\pm1\}$ splits for $d\le1$. For $d=2$ it does not split; its group is the Weyl group of type~$D_4$.
\end{abstract}

\section{Introduction}\label{sec-intro}

Let $G$ be a graph without loops and multiple edges, not necessarily finite, in which
\begin{enumerate}
\item[(G1)] every edge lies in exactly one triangle;
\item[(G2)] for every triangle $t$, every vertex outside $t$ is joined to exactly one vertex of~$t$.
\end{enumerate}
With the vertices as points and the triangles as lines, these are the axioms of a generalized quadrangle with three points on each line, together with some degenerate cases. The finite examples are classical: the $3\times3$ grid, the $15$ pairs of a set of six elements with the $15$ partitions into three pairs, and the $27$ lines on a cubic surface with the $45$ tritangent planes. There are no others \cite[Theorem 7.3, pp.~91--92]{Cameron}.

Grothendieck meets these axioms in cote~74 of his Montpellier notes \cite[scan 93]{Grothendieck74}. He chooses a triangle $\{a_0,a_1,a_2\}$. The other vertices fall into three sets $\tE_0,\tE_1,\tE_2$, where $\tE_i$ consists of those joined to $a_i$. Each $\tE_i$ is a union of pairs, the edges whose triangle contains $a_i$. Let $E_i$ be the set of these pairs. The triangles with one vertex in each $\tE_i$ define a relation $\Delta\subset\tE_0\times\tE_1\times\tE_2$ with image $\Gamma\subset E_0\times E_1\times E_2$. He shows that the three projections of $\Gamma$ to two factors are bijective. Such a $\Gamma$ is a \emph{three-net} if it is not empty. He concludes that the classification consists of two questions: to describe the three-nets $\Gamma$, and to describe the systems of double covers of a given $\Gamma$ and among them those that satisfy the axioms \cite[scans 103--104]{Grothendieck74}. This paper answers the second question.

\paragraph{Double lifts.} We write $\tE_i=E_i\times\{\pm1\}$. A \emph{double lift} of $\Gamma$ is a subset $\Delta$ of $\tE_0\times\tE_1\times\tE_2$ that contains, over each triple in $\Gamma$, exactly two triples, which are exchanged by changing all three signs, and no other triples. To $\Delta$ we associate the graph $G(\Delta)$ with the vertices $a_0,a_1,a_2$ and the elements of $\tE_0$, $\tE_1$, $\tE_2$. Its edges are those of the triangle $a_0a_1a_2$; the edges from $a_i$ to all points of $\tE_i$ and the edge between $(e,1)$ and $(e,-1)$ for $e\in E_i$; and the pairs from different sets $\tE_i$ that occur in a triple of~$\Delta$. The lift is \emph{admissible} if $G(\Delta)$ satisfies (G1) and (G2). Every graph with (G1) and (G2) in which the $\tE_i$ are not empty arises in this way from each of its triangles. The condition that the edges coming from three different triples of $\Delta$ must not form a further triangle is necessary here; see \cite[\S56]{Reading}. For $e\in E_i$ the interchange of $(e,1)$ and $(e,-1)$ is called a \emph{switch}. It carries a lift of $\Gamma$ to a lift of $\Gamma$.

\begin{mainthm}\label{thm-matrices}
Let $c\ge1$ be the number of elements of each $E_i$. If $c$ is finite, then the admissible double lifts of all three-nets on $E_0,E_1,E_2$ correspond to the triples $A,B,C$ of $c\times c$ matrices with entries $\pm1$ for which
\begin{equation}\label{eq-cyclic}
AB=(2-c)C\T,\qquad BC=(2-c)A\T,\qquad CA=(2-c)B\T .
\end{equation}
Such triples exist only for $c=1,2,4$, and for $c=4$ the three matrices are Hadamard matrices. For infinite $c$ there is no admissible lift.
\end{mainthm}

\begin{mainthm}\label{thm-class}
A three-net $\Gamma$ has an admissible double lift if and only if it is isomorphic to
\[
\Gamma_V=\{(x,y,z)\in V^3:x+y+z=0\},\qquad V=\F_2^d,\quad d\in\{0,1,2\}.
\]
In this case any two admissible lifts of $\Gamma$ differ by switches.
\end{mainthm}

Theorem~\ref{thm-class} fixes the three sets $E_i$ and the net, and so says more than the uniqueness of the three graphs with $9$, $15$ and $27$ vertices. It determines which signs are possible over a given addition table.

\begin{mainthm}\label{thm-aut}
Every isomorphism between three-nets with admissible double lifts that preserves the three classes lifts in exactly two ways to an isomorphism of the double lifts. For $\Gamma_V$ this gives a central extension
\begin{equation}\label{eq-ext}
1\longrightarrow\{\pm1\}\longrightarrow\Aut(\Delta)\longrightarrow(V\times V)\rtimes\GL(V)\longrightarrow1
\end{equation}
of order $2$, $8$, $192$ for $d=0,1,2$. It splits for $d\le1$. For $d=2$ the preimage of $V\times V$ is an extraspecial group of order $32$ and type $+$, the extension does not split, and $\Aut(\Delta)$ is the Weyl group of type~$D_4$.
\end{mainthm}

\paragraph{What was known.} The classification of the graphs is classical, and the restriction $c\in\{1,2,4\}$ holds without assuming finiteness; see \cite[Theorem 7.3]{Cameron} and \cite{Brouwer}. That generalized quadrangles with lines of four or five points and at least three lines through each point are finite was proved by Brouwer \cite{BrouwerFour} and Cherlin~\cite{Cherlin}. For $c=4$, the group in Theorem~\ref{thm-aut} is the stabiliser in the Weyl group of type $E_6$ of the three lines of a tritangent plane. What we add is the equivalence with the equations \eqref{eq-cyclic}, a short proof of the restriction on $c$ from two rows of $A$, and the explicit solution with the uniqueness over a labelled net.

\section{From graphs to matrices}\label{sec-matrices}

Let $\Delta$ be an admissible lift of $\Gamma$, and write $\Gamma$ as a multiplication table $k=L(i,j)$ with $(i,j,k)\in\Gamma$. For fixed $j$, and for fixed $i$, the map $L$ is a bijection in the other variable. In particular the sets $E_i$ have the same number $c$ of elements.

Each pair $(i,j)$ lies in exactly one triple of $\Gamma$, and the two triples of $\Delta$ above it are opposite. So the points over $i$ are joined to the points over $j$ by a perfect matching, and there is a sign $A_{ij}$ such that $(i,\varepsilon)$ is joined to $(j,\delta)$ if and only if $\varepsilon\delta=A_{ij}$. In the same way we get signs $B_{jk}$ and $C_{ki}$ for the other two pairs of classes. The points over $i,j,k$ contain two opposite triangles of the graph if $A_{ij}B_{jk}C_{ki}=1$, and none otherwise.

\begin{lemma}\label{lem-signs}
Signs $A_{ij}$, $B_{jk}$, $C_{ki}$ come from an admissible lift of a three-net if and only if
\begin{equation}\label{eq-one}
\text{for any two of $i,j,k$ there is exactly one value of the third with }A_{ij}B_{jk}C_{ki}=1.
\end{equation}
The net is then given by $L(i,j)=k\Leftrightarrow A_{ij}B_{jk}C_{ki}=1$. For finite $c$ the condition \eqref{eq-one} is equivalent to \eqref{eq-cyclic}.
\end{lemma}
\begin{proof}
If the lift is admissible, then \eqref{eq-one} is (G1) for the edges between different classes. Assume \eqref{eq-one}. Then the triples $(i,j,k)$ with $A_{ij}B_{jk}C_{ki}=1$ form a three-net, and the triangles above them form a double lift. Each edge between different classes lies in exactly one of these triangles. An edge at a vertex $a_i$ or inside a set $\tE_i$ lies only in the triangle $a_0a_1a_2$ or in the triangle formed by $a_i$ and a pair. So (G1) holds.

For (G2), the triangle $a_0a_1a_2$ and the triangles that consist of some $a_i$ and a pair over $E_i$ are clear, because of the matchings. Let $t$ be a triangle with one vertex in each $\tE_i$. A vertex $a_i$ is joined to exactly one vertex of $t$. Let $w\in\tE_0$ be outside $t$, and let $u\in\tE_0$ and $v_1,v_2$ be the vertices of $t$. If $w$ is the other point of the pair of $u$, then it is joined to $u$ and, by the matchings, not to $v_1,v_2$. Otherwise it is not joined to $u$. It is not joined to both $v_1$ and $v_2$, because the edge $v_1v_2$ lies only in $t$. If it were joined to neither, then the other point of the pair of $w$ would be joined to both, with the same contradiction. So $w$ is joined to exactly one vertex of~$t$.

If $c$ is finite, then \eqref{eq-one} says that the $c$ signs $A_{ij}B_{jk}C_{ki}$ with two fixed indices have sum $2-c$. This is \eqref{eq-cyclic}.
\end{proof}

\section{Two rows}\label{sec-rows}

The next lemma is the main step. It holds for index sets of any size.

\begin{lemma}\label{lem-rows}
Assume \eqref{eq-one}. Let $i\ne i'$ and let $k$ be arbitrary. Then
\[
A_{ij}A_{i'j}=-C_{ki}C_{ki'}\quad\text{for the two indices $j$ with $L(i,j)=k$ or $L(i',j)=k$,}
\]
and $A_{ij}A_{i'j}=C_{ki}C_{ki'}$ for all other $j$.
\end{lemma}
\begin{proof}
By \eqref{eq-one}, $A_{ij}B_{jk}C_{ki}$ is $1$ if $L(i,j)=k$ and $-1$ otherwise. Multiply this with the same statement for $i'$; the factor $B_{jk}$ cancels. The two conditions $L(i,j)=k$ and $L(i',j)=k$ do not hold for the same $j$, since $i\neq i'$.
\end{proof}

\begin{proposition}\label{prop-size}
If \eqref{eq-one} holds, then $c\in\{1,2,4\}$. If $c=4$, then $A$, $B$ and $C$ are Hadamard matrices, that is, two different rows are orthogonal.
\end{proposition}
\begin{proof}
Let $c\ge3$, choose $i\ne i'$, and consider the function $f(j)=A_{ij}A_{i'j}$. By Lemma~\ref{lem-rows}, for each $k$ the two indices $j$ with $L(i,j)=k$ or $L(i',j)=k$ form a set $D_k$ of two elements on which $f$ has one value, and $f$ has the other value outside~$D_k$.

Suppose that $c=3$ or $c\ge5$, possibly infinite. Then only one of the two sets $f^{-1}(1)$ and $f^{-1}(-1)$ has exactly two elements, and $D_k$ is this set for every~$k$. But the index $j$ with $L(i,j)=k$ runs through all of $E_1$ when $k$ varies. So $E_1=D_k$ has two elements, a contradiction.

For $c=4$ the function $f$ has each of the values $\pm1$ twice, so the rows $i$ and $i'$ of $A$ are orthogonal. The conditions are cyclically symmetric, and the same holds for $B$ and~$C$.
\end{proof}

Lemma~\ref{lem-signs} and Proposition~\ref{prop-size} prove Theorem~\ref{thm-matrices}.

\section{Solution of the equations}\label{sec-solution}

Switches by signs $r_i,s_j,t_k$ change the matrices to
\begin{equation}\label{eq-switch}
r_iA_{ij}s_j,\qquad s_jB_{jk}t_k,\qquad t_kC_{ki}r_i,
\end{equation}
and do not change the net. Mark one element $0$ in each $E_i$. We call a solution \emph{normalised} if the row and the column of $A$ with index $0$ and the row of $B$ with index $0$ consist of ones. With $s_j=A_{0j}$, $r_i=A_{i0}A_{00}$ and $t_k=B_{0k}A_{00}$ one gets a normalised solution. If \eqref{eq-switch} carries a normalised solution to a normalised one, then all $r_i$, $s_j$ and $t_k$ are equal, and the switch acts trivially. So every solution can be switched to exactly one normalised solution.

For $c=1$ the only normalised solution is $A=B=C=(1)$.

\begin{proposition}\label{prop-two}
For $c=2$ there are two normalised solutions, with $\eta\in\{\pm1\}$:
\[
A=\begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
B=\begin{pmatrix}1&1\\-1&-1\end{pmatrix},\qquad
C=\eta\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
If the sets $E_i$ are identified with $\F_2$, the net is $i+j+k=0$ for $\eta=1$ and $i+j+k=1$ for $\eta=-1$.
\end{proposition}
\begin{proof}
Here \eqref{eq-cyclic} reads $AB=BC=CA=0$. So $A$ is singular, and normalisation leaves only the matrix above. Then $AB=0$ gives $B$, and $BC=CA=0$ give $C$ up to sign. Finally $A_{ij}B_{jk}C_{ki}=\eta(-1)^{i+j+k}$.
\end{proof}

Let $c=4$. We identify each $E_i$ with $V=\F_2^2$, the marked element being the zero vector. Let $b(u,v)=u_1v_2+u_2v_1$ be the nondegenerate alternating form on $V$. It is invariant under $\GL(V)$, and $\GL(V)$ consists of all permutations of $V$ that fix zero. For $d\in V$ define $q_d:V\to\F_2$ by
\begin{equation}\label{eq-q}
q_0(x)=x_1+x_2+x_1x_2,\qquad q_d(x)=q_0(x)+b(d,x),
\end{equation}
so that $q_0$ is $1$ on the three nonzero vectors, and $q_d$ for $d\ne0$ is $1$ exactly at $d$. These are the four functions $q:V\to\F_2$ with $q(0)=0$ that take the value $1$ an odd number of times. They satisfy $q_d(x+y)=q_d(x)+q_d(y)+b(x,y)$. Put $\varepsilon_0=-1$ and $\varepsilon_d=1$ for $d\ne0$. Then
\begin{equation}\label{eq-gauss}
\sum_{x\in V}(-1)^{q_d(x)+b(x,t)}=2\varepsilon_d(-1)^{q_d(t)}\qquad(t\in V),
\end{equation}
since $q_d(x)+b(x,t)=q_d(x+t)+q_d(t)$ and the sum for $t=0$ is $2\varepsilon_d$.

\begin{proposition}\label{prop-four}
For $c=4$ the normalised solutions are
\begin{equation}\label{eq-four}
A_{ij}=(-1)^{b(\alpha i,j)},\qquad B_{jk}=(-1)^{q_d(j)+b(\beta j,k)},\qquad C_{ki}=-\varepsilon_d(-1)^{q_d(\alpha i+\beta^{-1}k)},
\end{equation}
with $\alpha,\beta\in\GL(V)$ and $d\in V$. The net is given by
\begin{equation}\label{eq-L}
L(i,j)=\beta(\alpha i+j+d).
\end{equation}
The net determines $\alpha$, $\beta$ and $d$. In particular there are $144$ normalised solutions, and they belong to different nets.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop-size} the matrices $A$ and $B$ are Hadamard. The first row of $A$ consists of ones, so each other row has two entries $1$ and two entries $-1$, and it starts with $1$. Such a row is one of the three nontrivial characters $j\mapsto(-1)^{b(v,j)}$ of $V$, and different rows are different characters. So $A$ has the form in \eqref{eq-four}. In the same way each row of $B$ except the first is $\pm1$ times a nontrivial character. This gives $B_{jk}=(-1)^{q(j)+b(\beta j,k)}$ with $\beta\in\GL(V)$ and a function $q$ with $q(0)=0$. Since $\beta$ preserves $b$,
\[
(AB)_{ik}=\sum_{j\in V}(-1)^{q(j)+b(j,\,\alpha i+\beta^{-1}k)} .
\]
By \eqref{eq-cyclic} this is $\pm2$ for all $i,k$. For $i=k=0$ it follows that $q$ takes the value $1$ an odd number of times, so $q=q_d$ for some $d$. Now \eqref{eq-gauss} and $AB=-2C\T$ give~$C$.

Conversely, for all $\alpha,\beta,d$ the matrices $A$ and $B$ in \eqref{eq-four} are normalised Hadamard matrices, and $AB=-2C\T$ with $C$ as in \eqref{eq-four}. Then $BC=-\tfrac12BB\T A\T=-2A\T$ and $CA=-\tfrac12B\T A\T A=-2B\T$.

Put $t=\alpha i+\beta^{-1}k$. By \eqref{eq-q} and the formula for $q_d(x+y)$ we have $A_{ij}B_{jk}C_{ki}=-\varepsilon_d(-1)^{q_d(j+t)}$, and this is $1$ exactly for $j+t=d$. This is \eqref{eq-L}. Finally $L(0,0)=\beta d$, $L(0,j)-L(0,0)=\beta j$ and $L(i,0)-L(0,0)=\beta\alpha i$ determine $\beta$, $\alpha$ and $d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-class}]
By Propositions~\ref{prop-size}, \ref{prop-two} and~\ref{prop-four} the net of an admissible lift is, up to independent bijections of the three sets, the addition table of $\F_2^d$ with $d\le2$, and this is $\Gamma_V$. Conversely the solutions with $d=0$ in \eqref{eq-four}, with $\eta=1$ and with $c=1$ give lifts of $\Gamma_V$. Let $\Delta$ and $\Delta'$ be two lifts of one net. Both can be switched to normalised solutions. These have the same net, so they are equal by Propositions~\ref{prop-two} and~\ref{prop-four}.
\end{proof}

\section{Lifting isomorphisms}\label{sec-aut}

\begin{proof}[Proof of Theorem~\ref{thm-aut}]
Let $\varphi:\Gamma\to\Gamma'$ be an isomorphism that preserves the classes, and let $\Delta$, $\Delta'$ be admissible lifts. The pullback of $\Delta'$ along $\varphi$ is an admissible lift of $\Gamma$, so by Theorem~\ref{thm-class} it differs from $\Delta$ by switches. This gives a lift of $\varphi$. Two lifts differ by an automorphism of $\Delta$ over the identity of $\Gamma$. Such an automorphism consists of switches with signs $r_i,s_j,t_k$ that preserve $A,B,C$. By \eqref{eq-switch} we get $r_i=s_j=t_k$ for all $i,j,k$. So there are exactly two lifts, and the kernel in \eqref{eq-ext} is central.

An automorphism of $\Gamma_V$ is a triple of bijections $f,g,h$ of $V$ with $f(x)+g(y)=h(x+y)$. Setting $y=0$ and $x=0$ one finds $f(x)=\gamma x+a$, $g(y)=\gamma y+a'$ and $h(z)=\gamma z+a+a'$ with an additive bijection $\gamma$. This is the group $(V\times V)\rtimes\GL(V)$, of order $1$, $4$ and $96$.

Let $d=2$. We use the solution \eqref{eq-four} with $\alpha=\beta=1$ and $d=0$, that is,
\[
A_{ij}=(-1)^{b(i,j)},\qquad B_{jk}=(-1)^{q_0(j)+b(j,k)},\qquad C_{ki}=(-1)^{q_0(i+k)}.
\]
Let $(a,a')\in V\times V$ act by $i\mapsto i+a$, $j\mapsto j+a'$, $k\mapsto k+a+a'$. A lift maps $(i,\varepsilon)$ to $(i+a,r_i\varepsilon)$ and $(j,\delta)$ to $(j+a',s_j\delta)$, and compatibility with $A$ means $A_{i+a,j+a'}=r_is_jA_{ij}$, that is
\[
r_is_j=(-1)^{b(i,a')+b(a,j)+b(a,a')}.
\]
So $r_i=\rho(-1)^{b(i,a')}$ with a constant sign $\rho$. Composing two lifts we find that the lifts of $(a_1,a_1')$ and $(a_2,a_2')$ commute up to the sign
\[
(-1)^{b(a_1,a_2')+b(a_2,a_1')},
\]
and that the square of a lift of $(a,a')$ is $(-1)^{b(a,a')}$. The exponent in the first formula is a nondegenerate alternating form on $V\times V$, and the exponent in the second is the quadratic form that belongs to it. It vanishes on the plane $a=0$. So the preimage of $V\times V$ is an extraspecial group of order $32$ and type~$+$. It is not commutative. Therefore \eqref{eq-ext} does not split over $V\times V$, and hence does not split.

The graph $G(\Delta)$ is the graph of the $27$ lines on a smooth cubic surface, with two lines joined if they intersect; its group is the Weyl group of type $E_6$, of order $51840$, and it acts transitively on the $45$ tritangent planes. $\Aut(\Delta)$ is the group of automorphisms that fix the three lines $a_0,a_1,a_2$ of a tritangent plane. It has order $192=51840/(45\cdot6)$. It contains the reflections in the roots orthogonal to the classes of these three lines. These roots form a system of type $D_4$, whose Weyl group has order $192$.

Let $d=1$. In Proposition~\ref{prop-two} with $\eta=1$ we have $A_{i+a,j+a'}=A_{ij}$, $B_{j+a',k+a+a'}=(-1)^{a'}B_{jk}$ and $C_{k+a+a',i+a}=(-1)^{a'}C_{ki}$. So $r_i=s_j=\rho$ and $t_k=\rho(-1)^{a'}$ define the two lifts of $(a,a')$. All of them have square one, so the group of order eight is elementary abelian and the extension splits. For $d=0$ the quotient is trivial.
\end{proof}

\section{A coordinate projection}\label{sec-projection}

Grothendieck also considers, for a vertex $a$, the vertices that are not joined to $a$. Each of them is joined to exactly one of the two other vertices of each triangle through~$a$. This gives a map $\pi_a$ from the set $Y$ of these vertices to a product of $c+1$ sets with two elements \cite[scans 128--130]{Grothendieck74}. One might hope to classify the graphs by means of this map, if it were injective.

\begin{proposition}
For $c=1$ the map $\pi_a$ is bijective, with $4$ elements on both sides. For $c=2$ the set $Y$ has $8$ elements, and every fibre of $\pi_a$ has two elements. For $c=4$ the map is injective, and its image is a coset of a subgroup of index two in $\F_2^5$.
\end{proposition}
\begin{proof}
Take $a=a_0$ and a triangle $a_0a_1a_2$. Then $Y=\tE_1\cup\tE_2$. The coordinate that belongs to this triangle distinguishes $\tE_1$ and $\tE_2$. The coordinates of $(j,\delta)$ for the $c$ other triangles are $\delta A_{ij}$, $i\in E_0$, and those of $(k,\gamma)$ are $\gamma C_{ki}$. For $c=2$ the columns of $A$ are proportional, and so are the rows of $C$, by Proposition~\ref{prop-two}. This gives the fibres with two elements. For $c=4$ the columns of $A$ are orthogonal to each other, and so are the rows of $C$. So the eight vectors $\pm A_{*j}$ are different, and so are the eight vectors $\pm C_{k*}$. In a normalised solution the product of the entries in each column of $A$ is $1$, and in each row of $C$ it is $-1$, because $q_d$ takes the value $1$ an odd number of times. With the sign $1$ for $\tE_1$ and $-1$ for $\tE_2$ as the fifth coordinate, the product of all five coordinates is $1$ for each of the $16$ elements of $Y$.
\end{proof}

\section{Where the results come from}\label{sec-origin}

The axioms, the description by double covers and the question are Grothendieck's, in cote~74, scans 93 to~104. GPT-6 Astra (OpenAI, ChatGPT Pro mode) found the equations \eqref{eq-cyclic}, the classification and the formulas of Section~\ref{sec-solution} in two runs on 20 and 30 November 2026, using the classification of generalized quadrangles for the restriction on~$c$. Claude Opus~5.5 (Anthropic, effort max) checked that text on 30 November 2026 and found the $1$, $2$, $0$ and $144$ normalised solutions for $c=1,2,3,4$ with a program. These results are also in Book~IV of our series on Grothendieck's work \cite{BookIV}; its edition of January 2027, written by GPT-6.3 Astra (OpenAI, in Codex, reasoning effort ultra), adds that the extension \eqref{eq-ext} does not split for $d=2$. On 3 January 2027 Claude Opus~5.6 (Anthropic, effort max, in Claude Code) found Lemma~\ref{lem-rows} and the proofs that rest on it, determined the groups in Theorem~\ref{thm-aut}, repeated the computation of the solutions, and wrote this text. Beyond what is in the cited literature, the mathematics here has not yet been reviewed in full by a human reader. To the extent that rights exist in this text, they are dedicated to the public domain under CC0~1.0.

\end{document}